\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{booktabs,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{075D65}
\definecolor{rust}{HTML}{A84819}
\usepackage[colorlinks,allcolors=ink,pdftitle={How many points can a Wachspress map identify?}]{hyperref}
\hypersetup{pdfauthor={Fabien Stepho},
  pdfsubject={Injectivity and fibre sizes for maps between convex polytopes},
  pdfkeywords={Wachspress coordinates, convex polytopes, barycentric maps, Lean 4}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\inter}{\operatorname{int}}

\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\vspace*{-25pt}
{\centering
  {\LARGE How many points can a Wachspress map identify?\par}
  \vspace{6pt}
  {\large Fabien Stepho}\enspace\textperiodcentered\enspace Independent researcher, France\par
  {\small\href{mailto:stepho.fabien.research@gmail.com}{stepho.fabien.research@gmail.com}\par
  \href{https://orcid.org/0009-0006-6271-2275}{ORCID 0009-0006-6271-2275}
  \enspace\textperiodcentered\enspace 1 January 2027
  \enspace\textperiodcentered\enspace
  \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}}
\begin{abstract}
Move the vertices of a convex three-polytope, preserving its face
lattice, and transport interior points by their Wachspress coordinates.
Examples with three preimages of one point are known. How large can
this number be? Suppose corresponding vertices agree in $3-k$
specified coordinates, where $k=1,2,3$. For $n$ vertices the
maximum number of preimages with invertible derivative has order
$n^k$. The same orders hold for the largest
finite fibre and for the maximum number of connected components of a
fibre. We obtain the lower bounds by splitting barycentric weights
so that successive pieces contribute with alternating signs in each
free coordinate.
We illustrate the phenomenon with a map between two octahedra that
sends three specified interior points to the origin.
\end{abstract}

\section{Three points on an axis}

Tolmachev~\cite[Theorem~1]{tol} and Kravatskiy~\cite[Theorem~1]{k}
give six-vertex examples with three preimages. We start with a
symmetric example where the three heights can be read off exactly.
Our question is what happens as the vertex count grows
(Theorem~\ref{thm:growth}).

Keep the north and south poles of an octahedron fixed. Lower one
opposite pair of vertices from height $7$ to $-8$ and raise the other
pair from $-7$ to $8$. Follow the point at height $3$ on the axis.
The last column below gives its weights, one per vertex.
\[
\begin{array}{c@{\quad}ccc}
\toprule
 & \text{Source} & \text{Target} &\text{Weight}\\
\midrule
 X_\pm&(\pm1,0,7)&(\pm1,0,-8)&153/630\\
 Y_\pm&(0,\pm1,-7)&(0,\pm1,8)&90/630\\
 N&(0,0,9)&(0,0,9)&128/630\\
 S&(0,0,-9)&(0,0,-9)&16/630\\
\bottomrule
\end{array}
\]
The two horizontal coordinates cancel in pairs. Compute the height
with the same six weights in the source and in the target.
\[
 \frac{7(306-180)+9(128-16)}{630}=3,\qquad
 \frac{-8(306-180)+9(128-16)}{630}=0.
\]
By symmetry the point at height $-3$ also goes to the origin, which
stays fixed. Figure~\ref{fig:axis} shows where the reversal occurs.

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=1.38cm,y=5cm,font=\small]
\draw[gray!85,-{Stealth}] (-4,0)--(4.15,0) node[right,black] {$t$};
\draw[gray!85,-{Stealth}] (0,-.224)--(0,.224) node[above,black] {$H(t)$};
\draw[gray!55,dashed] (-3.82,.1)--(3.82,.1) (-3.82,-.1)--(3.82,-.1);
\node[left] at (-3.82,.10) {$0.1$};
\node[left] at (-3.82,-.10) {$-0.1$};
\draw[ink,very thick,domain=-3.78:3.78,samples=121] plot (\x,{24*\x*(\x*\x-9)/(2619-11*\x*\x)});
\foreach \x in {-3,0,3} \fill[rust] (\x,0) circle (2.1pt);
\node[above left] at (-3,0) {$-3$};
\node[below left] at (0,0) {$0$};
\node[below right] at (3,0) {$3$};
\end{tikzpicture}
\caption{The image height vanishes at $t=-3,0,3$.
Near the centre an upward step moves the image down. Only the central part of the axis is shown,
with the vertical scale enlarged.}\label{fig:axis}
\end{figure}

\newpage
\head{The weights}
Let $P,Q$ be full-dimensional convex polytopes in $\R^3$.
Label their vertices $p_i,q_i$ so that the correspondence induces
an isomorphism of face lattices. For $x\in\inter P$, form the polar
\[
 K_x=(P-x)^\circ=\{u:\langle u,p_i-x\rangle\le1\text{ for all }i\}.
\]
Let $F_i(x)$ be the facet where the $i$th inequality is tight. Following
Winter~\cite[(3.4), Definition~4.2]{winter}, put
\[
 W_i(x)=\frac{\operatorname{area} F_i(x)}{\|p_i-x\|},\qquad
 \alpha_i(x)=\frac{W_i(x)}{\sum_j W_j(x)},\qquad
 \Phi(x)=\sum_i\alpha_i(x)q_i .
\]
Here $\Phi$ is the \emph{Wachspress map}, $W_i$ the raw weight and
$\alpha_i$ the normalized weight.
Each $W_i$ is three times the volume of the pyramid from $0$ to $F_i$.
The sum of the outward unit normals weighted by facet area is zero,
by the divergence theorem applied to constant fields. Hence
$\sum_i\alpha_i(x)p_i=x$. Thus $\Phi$ preserves any coordinate on
which corresponding vertices agree.

\begin{theorem}\label{thm:collision}
The two labelled octahedra in the table have the same faces.
For $|t|<9$ their Wachspress map satisfies
\[
 \Phi(0,0,t)=(0,0,H(t)),\qquad
 H(t)=\frac{24t(t^2-9)}{2619-11t^2}.
\]
In particular the three distinct interior points at heights $-3,0,3$
on this axis have the same image.
\end{theorem}

\begin{proof}
Replace the heights of the two pairs by $a,-a$, where $|a|<9$.
At $(0,0,t)$ the polar has the description
\[
 -\frac1{9+t}\le w\le\frac1{9-t},\qquad
 |u|\le1+(t-a)w,\qquad |v|\le1+(t+a)w .
\]
Both half-widths are positive even at the ends. The polar is bounded,
so the point is interior. Each polar vertex has one equality from each
pair. Dually the facets of the hull are exactly the eight triangles
obtained by choosing one vertex from each pair.

On an $X$ facet, $u=\pm(1+(t-a)w)$, so the area element is
$dS=\sqrt{1+(t-a)^2}\,dv\,dw=\|X_\pm-(0,0,t)\|\,dv\,dw$.
Integrate the width $2(1+(t+a)w)$ between the displayed limits.
Interchange $a$ and $-a$ for $Y$, and use the two end rectangles for
the poles. The weights before normalization are
\[
 W_X=\frac{36(81+at)}{(81-t^2)^2},\quad
 W_Y=\frac{36(81-at)}{(81-t^2)^2},\quad
 W_{N,S}=\frac{4(81-a^2)}{(9\mp t)^3}.
\]
At $a=7$, $t=3$, multiplication by $216$ gives the four numerators
in the table. At $a=7$ and general $t$, divide
$-16W_X+16W_Y+9W_N-9W_S$ by $2W_X+2W_Y+W_N+W_S$ to obtain $H$.
\end{proof}

A preimage $x$ is \emph{regular} if $D\Phi(x)$ is invertible.
Here the preserved horizontal coordinates force every preimage of
the origin onto the axis. At the three crossings $\det D\Phi=H'(t)$
is nonzero, so all three are regular. Smoothness in the interior
also follows from the polynomial description below.

\section{The maximum with prescribed coordinates}

For convex polygons with corresponding cyclic orders, Floater and
Kosinka~\cite[Theorem~3]{fk} proved injectivity. Winter proved
surjectivity in all dimensions~\cite[Lemma~4.9]{winter} and recorded
the conjecture that for every pair of combinatorially equivalent
convex polytopes in dimension $d\ge3$, the corresponding Wachspress
map $P\to Q$ is injective~\cite[Conjecture~5.11]{winter}. He credits
Floater~\cite[slide~26]{talk}.
Tolmachev~\cite[Theorem~1 and Section~2]{tol} disproves it with a
projectively equivalent pair and proves the sharp vertex threshold
$d+3$ in dimension $d\ge3$. Kravatskiy~\cite[Theorem~1]{k} also
disproves it, using rational octahedra and an axial reversal.
His note includes a Lean formalization. Both examples give three
preimages in dimension three. We keep this dimension fixed.

The distinction between surjectivity and injectivity matters in cage
deformation. Kosinka and Barton~\cite[Theorem~5.2]{kb} give a sufficient
test for injectivity for cube-like cages using signs of oriented
volumes. The example above shows why one might need a condition
beyond convexity and the matching of faces in three dimensions.

Fix $k\in\{1,2,3\}$. Require $3-k$ specified coordinates to agree at
each pair $p_i,q_i$, allowing the other $k$ to vary. We can permute
the axes to choose which coordinates to fix. For $n\ge4$ let $M_k(n)$
be the maximum, over such pairs with $n$ vertices each and targets
$y\in\inter Q$, of the number of regular points $x\in\inter P$
with $\Phi(x)=y$. A fibre means $\Phi^{-1}(y)\cap\inter P$.

\begin{theorem}\label{thm:growth}
For $k=1,2,3$ and $\Delta=2n-7$,
\[
 M_k(n)\le\Delta^k,\qquad M_k(n)=\Theta(n^k).
\]
For each $k$ there are constants $c_k>0$ and $n_k$ such that for every
$n\ge n_k$ one can choose a single such pair and a nonempty open set
$U\subset\inter Q$ with the following property. For every $y\in U$
the fibre is finite, consists entirely of regular points and contains
at least $c_k n^k$ points. For $k=3$ one may require all facets of both
polytopes to be triangular.

The largest finite fibre, the maximum number of isolated points of a
fibre and the maximum number of connected components of a fibre all
have order $n^k$. The last number is at most $\Delta(2\Delta-1)^{k-1}$.
\end{theorem}

\head{The upper bounds}
Warren~\cite{warren} extended Wachspress's polygonal
construction~\cite{wach} to convex polytopes. We use its polar form to bound
the degree. Let $P$ have $b$ facets, with positive interior slacks
$\ell_j(x)=c_j-\langle n_j,x\rangle$. The vertices of $K_x$ are
$n_j/\ell_j(x)$. Triangulate each facet of $K_x$ from one of its
vertices in the fixed cyclic order. Each pyramid volume is a sum
of absolute determinants divided by six, as in Ju, Schaefer, Warren
and Desbrun~\cite[Sections~3.1 and~3.3, (3)]{ju}. Each determinant has constant
sign and has three distinct slacks in its denominator. Thus
$N_i=W_i\prod_j\ell_j$ is polynomial of degree at most $b-3\le\Delta$
by Euler's formula. All $N_i$ are positive inside.

Fix the preserved coordinates of $x$ at their values in $y$. In the
remaining $k$ coordinates the equations are
\[
 \sum_i N_i(x)(q_{i,h}-y_h)=0,\qquad h\text{ free}.
\]
At a regular preimage their Jacobian is invertible. Indeed the fixed
coordinates give an identity block and clearing the denominator
multiplies the remaining rows at a zero by $\sum_i N_i$. Each such
zero is isolated also over $\mathbb C$. B\'ezout's bound for isolated
solutions~\cite[Theorem~1.1]{sottile} gives $\Delta^k$.

As $x$ tends to the boundary, any limit of its weights represents the
boundary point by a convex combination. A supporting plane forces
all positive coefficients onto a proper face. Their images lie in a
proper face of $Q$. Consequently the inverse image of any compact
subset of $\inter Q$ is compact in $\inter P$. In particular the
fibre is both open and closed in the real zero set of the restricted
equations, being cut out by the open interior and compact there.
It is a union of connected components. Milnor's bound on the sum
of Betti numbers~\cite[Theorem~2]{milnor} now gives the asserted
component bound, which also bounds the number of isolated points.

\head{Where to look for many preimages}
For a simple polytope, Kohn and Ranestad~\cite[(1.5)]{kr} call
$x\mapsto[N_1(x):\cdots:N_n(x)]$ the \emph{Wachspress map}, up to
fixed coordinate scalings. After accounting for these scalings,
projection using the source vertices recovers every $x\in\inter P$.
If the facet hyperplanes form a simple arrangement, this projection
gives a rational inverse on the Wachspress variety~\cite[Theorem~1.12]{kr}.
Here we project using the target vertices
$q_i$ instead. For a fixed $y$ the equations above cut out a linear
section in weight space. A high complex degree alone does not put its
real intersections inside the image of $\inter P$.

Our construction starts with one weight and divides it into $m$ pieces.
As the observation point moves, each piece in turn accounts for most
of the weight. Alternate signs give $m-1$ crossings. We arrange for
$k$ independent choices of crossing while spending only a constant
times $m$ vertices. The difficulty is that assigning signs freely to
the vertices generally destroys the faces. For one coordinate a roof
resolves this difficulty, for two a half-turn, and for three a subdivision of
three edges of an octahedron.

\section{Two limits and one function}\label{sec:limits}

We shall first add vertices to make two face lattices agree and then
let their weights disappear. Since we count regular preimages, we need
control of first derivatives as well as of values. Tolmachev uses
radial integration to obtain this control at a marked point for
stacking and truncation~\cite[Section~4, p.~5]{tol}. Here we need
a uniform version for groups of vertices on compact interior sets.

\begin{lemma}\label{lem:weights}
Suppose the vertices of a sequence of three-dimensional polytopes
have a fixed finite set of labels and converge label by label. Let $P$
be the hull of their limits, with nonempty interior. Group together
labels tending to the same vertex of $P$. On every compact subset of
$\inter P$ the sum of their weights converges in $C^1$ to that vertex's
weight. Each label tending to a nonextreme point has weight tending to
zero in $C^1$. Both assertions hold before and after normalization.
\end{lemma}

\begin{proof}
For a unit direction $u$ write $h_P(u)=\max_i\langle p_i,u\rangle$.
Outside finitely many great circles, a unique vertex attains this
maximum. In the directions $U_i$ maximizing at $p_i$ the ray from $0$ hits
$F_i(x)$ at distance $(h_P(u)-\langle x,u\rangle)^{-1}$. Integrating
in spherical coordinates gives
\begin{equation}\label{eq:angular}
 W_i(x)=\int_{U_i}\frac{d\sigma(u)}
                   {(h_P(u)-\langle x,u\rangle)^3},
\end{equation}
where $\sigma$ is surface area on the unit sphere.

The support functions converge uniformly. On a given compact interior
set the limiting denominator before cubing has a positive minimum over
all directions, so eventually the set is interior to every approximant.
The integrand and its $x$-derivative, with numerator $3u$ and fourth
power in the denominator, are uniformly bounded there. The integration
regions are independent of $x$, so we may differentiate under the
integral. In almost every direction all maximizing labels eventually belong to
the group converging to the unique maximizing vertex of $P$. For the grouped indicators
times either kernel the supremum of the error over the compact set
therefore tends to zero almost everywhere. Dominated convergence
proves both assertions for $W_i$. The total tends to a strictly
positive function, giving the normalized result.
\end{proof}

\begin{lemma}\label{lem:zeros}
Let a $C^1$ map $F$ on an open subset of $\R^d$ into $\R^d$ have
a finite list of distinct regular zeros. There are a compact
neighbourhood $K$ of this list and $\varepsilon>0$ such that if
$G$ is $C^1$ near $K$ and
\[
  \sup_K\|G-F\|\le\varepsilon,\qquad
  \sup_K\|DG-DF\|\le\varepsilon ,
\]
then every $\|y\|\le\varepsilon$ has at least one regular preimage
under $G$ near each listed zero, in disjoint balls inside $K$.
\end{lemma}
\begin{proof}
At a listed zero $z$, put $A=DF(z)$. Take disjoint closed balls
centred at the zeros, small enough that $\|I-A^{-1}DF\|<1/4$ on
the corresponding ball. Take their union as $K$. For small enough
$\varepsilon$, the map $x\mapsto x-A^{-1}(G(x)-y)$ has derivative
of norm less than $1/2$ throughout the ball and moves its centre
by less than half the radius. It contracts the ball into its interior.
At its fixed point $G(x)=y$ and $A^{-1}DG(x)$ is invertible.
\end{proof}

\head{Dividing one weight}
Place the origin inside the source. When the observation point
moves to $x$, the vertices of the polar move by
$\pi_x(u)=u/(1-\langle u,x\rangle)$, as one sees by translating
the facet inequalities. Consider a polar triangle $CAB$ and mark
$U(t)=(1-t)A+tB$ on its base. The points on the transported base
are spaced according to
\[
 \pi_x(U(t))=(1-g_r(t))\pi_x(A)+g_r(t)\pi_x(B),\qquad
 g_r(t)=\frac{rt}{1-t+rt},\quad
 r=\frac{1-\langle B,x\rangle}{1-\langle A,x\rangle}.
\]
Write $w_x(C,A,B)=|\det(\pi_x(C),\pi_x(A),\pi_x(B))|$.
A whole triangular facet contributes $W_i=w_x/2$ before normalization.
By linearity,
for $0\le u\le v\le1$,
\begin{equation}\label{eq:split}
 w_x(C,U(u),U(v))=(g_r(v)-g_r(u))\,w_x(C,A,B).
\end{equation}
Now let the three vertices of a sequence of triangles converge, possibly
to a degenerate triangle. For each triangle $w_x$ is an absolute
determinant independent of $x$ divided by three
affine slacks in $x$. If those slacks stay uniformly positive on
a compact set, both the values and the first derivatives converge,
even when the limiting determinant is zero.

Fix an integer $m\ge2$ for the rest of the constructions. Set
$t_0=0$, $t_m=1$ and
\[
 \frac{t_j}{1-t_j}=100^{j-m}\quad(1\le j<m),\qquad
 f(r)=\sum_{j=0}^{m-1}(-1)^j\bigl(g_r(t_{j+1})-g_r(t_j)\bigr).
\]
Thus $f$ measures the imbalance between the even and odd pieces.

\begin{lemma}\label{lem:roots}
For each $|s|\le1/10$ the equation $f(r)=s$ has exactly $m-1$
positive roots. They are simple, one in each interval $(R_{j+1},R_j)$
for $0\le j<m-1$, where $R_j=10\cdot100^{m-1-j}$. All exceed $10$.
\end{lemma}
\begin{proof}
At $r=R_j$ the left endpoint of piece $j$ has moved to at most
$1/11$, the right endpoint to at least $10/11$. The piece takes
at least $9/11$ of the total, so $(-1)^j f(R_j)\ge7/11$. This gives
a root in each interval. Clearing the $m-1$ linear denominators from
the interior nodes of $f-s$ gives a nonzero polynomial of degree at
most $m-1$. The roots found exhaust the degree.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=10cm,y=.56cm,font=\small]
\foreach \j/\p/\q/\labelr in {0/.909091/.999001/{10^5},1/.090909/.909091/{10^3},2/.000999/.090909/{10}}{
  \node[anchor=east] at (-.015,-\j) {$r=\labelr$};
  \fill[ink!80] (0,-\j-.26) rectangle (\p,-\j+.26);
  \fill[rust!80] (\p,-\j-.26) rectangle (\q,-\j+.26);
  \fill[ink!80] (\q,-\j-.26) rectangle (1,-\j+.26);
  \draw[thin] (0,-\j-.26) rectangle (1,-\j+.26);
  \draw (\p,-\j-.26)--(\p,-\j+.26) (\q,-\j-.26)--(\q,-\j+.26);
}
\foreach \j/\sgn in {0/+,1/-,2/+}
  \node[white] at (.5,-\j) {$\boldsymbol{\sgn}$};
\end{tikzpicture}
\caption{Three pieces of one weight at the three thresholds for $m=3$.
The sign marks the piece that dominates. The endpoints of the bar
stay at $0$ and $1$.}\label{fig:pieces}
\end{figure}

\section{One free coordinate}

\begin{proposition}\label{prop:linear}
For every $m\ge2$ there is a pair of polytopes with $3m+3$ vertices each whose
Wachspress map preserves both horizontal coordinates and has at least
$m-1$ regular preimages of every value in a nonempty open set.
\end{proposition}

\begin{proof}
We want an alternating sequence of target heights on each of two
chains. A ridge above the chains will let us prescribe these heights
while keeping a convex roof. In the source the ridge will disappear.

Put $s_j=1-2t_j$, choose $0<\delta<1/8$ and let
\[
 h_j=1-\delta(1-s_j^2),\qquad R(y)=\min_{0\le j\le m}(h_j-s_j y).
\]
Use the same footprint $|x|\le R(y)$ for both polytopes. It has tips
$(0,\pm1)$ and pairs $(\pm\rho_j,y_j)$ for $0\le j<m$, where
\[
 y_j=\delta(s_j+s_{j+1}),\qquad
 \rho_j=1-\delta(1+s_js_{j+1}).
\]
Indeed $h_i-s_i y_j-\rho_j=\delta(s_i-s_j)(s_i-s_{j+1})$ is strictly
positive except at the two defining indices. The $y_j$ decrease
strictly between $1/4$ and $-1/4$, and the two extreme lines
complete the boundary.

Take $b$ piecewise linear between consecutive levels, zero at the
tips and $-\tau(-1)^j$ at $y_j$. The following roofs and lower apices
specify the two hulls. Join each apex to every boundary edge of its roof.
\[
\begin{array}{lcc}
\toprule
 & \text{Roof height}&\text{Lower apex}\\
\midrule
 \text{Source} &-1+(2+\varepsilon)R(y)-\varepsilon |x|&(0,0,-1-\varepsilon)\\
 \text{Target} &b(y)+R(y)-|x|&(0,0,-1)\\
\bottomrule
\end{array}
\]
For $\varepsilon>0$ and sufficiently small $\tau>0$ at fixed $\delta$,
both roofs are concave with strict bends at $x=0$ and the same
levels $y_j$. Indeed all slope drops of $R$ persist in $b+R$.
Figure~\ref{fig:roof} shows how the ridge separates the two chains.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,line join=round]
\begin{scope}[scale=1.55]
\fill[ink!6] (0,1)--(.64,.39)--(.76,0)--(.64,-.39)--(0,-1)--(-.64,-.39)--(-.76,0)--(-.64,.39)--cycle;
\draw[thick] (0,1)--(.64,.39)--(.76,0)--(.64,-.39)--(0,-1)--(-.64,-.39)--(-.76,0)--(-.64,.39)--cycle;
\draw[ink,very thick] (0,1)--(0,-1);
\foreach \y/\w/\j in {.39/.64/0,0/.76/1,-.39/.64/2}{
 \draw[gray] (-\w,\y)--(\w,\y) node[right,black] {$y_{\j}$};
 \foreach \x in {-\w,\w} \fill (\x,\y) circle(1.35pt);
 \fill[ink] (0,\y) circle(1.6pt);
}
\node at (0,1.28) {Shared footprint};
\node[left,inner sep=4pt] at (0,1) {$1$};
\node[left,inner sep=4pt] at (0,-1) {$-1$};
\end{scope}
\foreach \u/\rise/\name/\gap in {5/.37/Source/{\varepsilon\rho_j},10/1.36/Target/{\rho_j}}{
 \begin{scope}[xshift=\u cm,yshift=-7mm]
 \node at (0,2.685) {\name};
 \draw[gray,dashed] (-1.68,0)--(1.68,0);
 \draw[thick] (-1.68,0)--(0,\rise)--(1.68,0);
 \draw[ink,thick] (0,0)--(0,\rise);
 \fill[ink] (0,\rise) circle(1.8pt) node[above,black] {$\gap$};
 \foreach \x/\lab in {-1.68/{-\rho_j},1.68/{\rho_j}}
  \fill (\x,0) circle(1.6pt) node[below] {$\lab$};
 \node[below] at (0,0) {$0$};
 \end{scope}
}
\end{tikzpicture}
\caption{Roof for $m=3$, drawn schematically with the levels spread
apart. In each section $y=y_j$ the label above the ridge gives its
height above the dashed chord. Only the source ridge flattens as
$\varepsilon\to0$. The lower apices are omitted.}\label{fig:roof}
\end{figure}

For a side $\sigma x+s_i y=h_i$, $\sigma=\pm1$, write
$d=1-(\sigma x+s_i y)/h_i$. The lower triangle in the source lies in
$z=-1+2\sigma x-\varepsilon d$. The gap to the roof is
\[
 2(R-\sigma x)+\varepsilon(R-|x|)+\varepsilon d,
\]
positive off the side. In the target at $\tau=0$ the lower plane is
$z=-d$, strictly below all roof vertices off that side. These finitely
many strict inequalities persist for small $\tau$. The upper and lower
faces each cover the footprint, with the same incidences in both
hulls. Counting the boundary vertices, the $m$ ridge vertices and the
apex gives $3m+3$.

Let $H_*(z)$ be the image height on the line $(0,1/4,z)$. First hold
$\delta,\tau$ fixed and let $\varepsilon$ tend to zero. The source tends to
\[
 P_\delta=\{(x,y,z):-1+2|x|\le z\le-1+2R(y)\}.
\]
Each ridge vertex becomes a midpoint of a boundary pair and the apex
becomes the midpoint of the tips. Their weights disappear by
Lemma~\ref{lem:weights}. The tips have zero target height.
Thus $H_*/\tau$ tends to the sum of the weights of the pairs of
$P_\delta$ with signs $-(-1)^j$, independent of $\tau$.

The polar of $P_\delta$ at $0$ has vertices
\[
 V_\sigma=(2\sigma,0,-1),\qquad U_i/(2h_i-1),\quad U_i=(0,2s_i,1).
\]
The dual triangle of a boundary vertex at level $y_j$ uses $V_\sigma$
and the two consecutive upper vertices of indices $j,j+1$.
As $\delta\to0$, these triangles divide two facets of the polar of the
tetrahedron with vertices $(\pm1,0,1),(0,\pm1,-1)$, since
$U_i=(1-t_i)U_0+t_iU_m$. The upper pair of tetrahedron vertices has
total weight $(1+z)/2$ by affine reproduction. The offset $1/4$ makes
the slacks at $U_0,U_m$ unequal. Formula~\eqref{eq:split} gives
\[
 \lim_{\delta\to0}\lim_{\varepsilon\to0} H_*(z)/\tau
 =-\frac{1+z}{2}f(r),\qquad r=\frac{3/2-z}{1/2-z}.
\]
Both limits hold in $C^1$ on compact subsets of $-1<z<1/2$.
Here $r$ increases from $5/3$ to infinity with positive derivative.
Choose disjoint closed intervals around the $m-1$ simple zeros given
by Lemma~\ref{lem:roots}. Choose $\delta$ small enough to preserve
these zeros in the signed sum, then $\tau$ small enough for convexity,
then $\varepsilon$ small enough for the scaled height. This uses
Lemma~\ref{lem:zeros} on the line. The preserved coordinates make each
resulting zero a regular preimage of $(0,1/4,0)$ in space. Local
inversion on disjoint neighbourhoods gives a common open set.
\end{proof}

\section{Two free coordinates}

\begin{proposition}\label{prop:quadratic}
For every $m\ge2$ there is a pair of polytopes with $10m+4$ vertices each whose
Wachspress map preserves height and has at least $(m-1)^2$ regular
preimages of every value in a nonempty open set.
\end{proposition}

\begin{proof}
Imagine a vertical prism. Halfway up, the two ends of each vertical edge
have the same weight. If their target positions are horizontally
opposite, they cancel. We shall build a target that makes this
half-turn possible, then perturb the top to leave a prescribed small
horizontal displacement. First we choose that displacement.

\head{Two corners of a square}
Cut the upper corners of $[-1,1]^2$ by using $y\ge-1$ and the
inequalities, for $\sigma=\pm1$ and $u=t_i$,
\[
 \ell_{\sigma,u}=(1-u)(1-y)+u(1-\sigma x)-\delta u(1-u)\ge0,
 \qquad 0<\delta<1.
\]
At consecutive nodes $u=t_j,v=t_{j+1}$ the intersection satisfies
$1-y=\delta uv$, $1-\sigma x=\delta(1-u)(1-v)$.
At node $w$ the slack is $\delta(w-u)(w-v)$ on the same side and
increases by $2|x|w$ on the opposite side. The two sides share the
line at $w=0$. Hence the polygon $C$ has $p=2m+2$ vertices $c_i$,
including the two lower corners.

Set $r_\sigma=(1-\sigma x)/(1-y)$. The absolute determinant of
the two incident normals is $v-u$. The unnormalized planar weight,
twice the corresponding polar triangle area, has limit
\[
 \frac{v-u}{\ell_{\sigma,u}\ell_{\sigma,v}}
 \ \longrightarrow\
 \frac{g_{r_\sigma}(v)-g_{r_\sigma}(u)}{r_\sigma(1-y)^2}
 \quad(\delta\to0).
\]
All denominators stay positive on compact subsets of the open square,
giving $C^1$ convergence there. Assign the vector $d_i=(-1)^j e_1$
to the right corner pieces, $(-1)^j e_2$ to the left, and zero to
the lower corners. Here $e_1,e_2$ are the planar coordinate vectors.
The average of the $d_i$ with the planar weights therefore tends to
a smooth positive factor times
\[
 \left(\frac{f(r_+)}{r_+},\frac{f(r_-)}{r_-}\right).
\]
Any two roots from Lemma~\ref{lem:roots} can be used independently.
Indeed
\[
 x=\frac{r_--r_+}{r_++r_-},\qquad y=1-\frac{2}{r_++r_-}
\]
give an interior point and a smooth inverse near each choice. All
$(m-1)^2$ zeros are regular. Fix $\delta$ small enough for them to
persist in disjoint neighbourhoods inside $C$.

\head{The common surface}
Mark three pairwise nonadjacent vertices of $C$, possible since $p\ge6$.
On each of the three counterclockwise chains between marks assign
strictly increasing parameters $t$ from $0$ to $1$, independent of the
nodes $t_j$. Give each column
heights $0,1,2$ and each unmarked column two more heights $t,1+t$.
There are $N=5p-6$ labels. Both realizations will use these heights.

In each strip $j\le z\le j+1$, $j=0,1$, draw the diagonal
$z=j+t$ in the parameter rectangle. In each resulting triangle
join nodes of equal parameter. Split each quadrilateral from upper
left to lower right, leaving the triangular end cells intact
(Figure~\ref{fig:strip}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=5.9cm,y=3.10cm,font=\small,baseline=1.1cm]
\draw[thick] (0,0) rectangle (1,1);
\draw[ink,very thick] (0,0)--(1,1);
\foreach \x in {.28,.58,.82} \draw[gray] (\x,0)--(\x,1);
\foreach \l/\r in {0/.28,.28/.58,.58/.82,.82/1}{
  \ifdim\l pt>0pt \draw[rust,thick,dashed] (\l,\l)--(\r,0);\fi
  \ifdim\r pt<1pt \draw[rust,thick,dashed] (\l,1)--(\r,\r);\fi
}
\foreach \x in {0,.28,.58,.82,1} \foreach \z in {0,\x,1}
  \fill (\x,\z) circle(1.6pt);
\node[left] at (0,0) {$A$}; \node[right] at (1,0) {$B$};
\node[left] at (0,1) {$D$}; \node[right] at (1,1) {$C'$};
\node[below] at (.28,0) {$l$}; \node[below] at (.58,0) {$r$};
\end{tikzpicture}
\hfill
\begin{tikzpicture}[x=1.09cm,y=1cm,font=\small,line join=round,baseline=1.15cm]
% Orthographic view at azimuth -46 degrees, elevation 17 degrees.
% Multiply the heights by 1.65 before projecting.
\coordinate (p0) at (-0.2419,-0.2837);
\coordinate (p1) at (0.9613,0.0806);
\coordinate (p2) at (-0.7193,0.2031);
\coordinate (p3) at (-2.9109,1.7901);
\coordinate (p4) at (0.8269,0.7348);
\coordinate (p5) at (2.084,2.2088);
\coordinate (p6) at (0.2419,3.4395);
\coordinate (p7) at (-0.9613,3.0752);
\coordinate (p8) at (0.7193,2.9527);
\fill[ink!9] (p0)--(p1)--(p4)--cycle;
\fill[ink!18] (p0)--(p4)--(p3)--cycle;
\fill[gray!16] (p6)--(p7)--(p8)--cycle;
\draw[gray!72,thin,densely dashed] (p1)--(p2)
  (p2)--(p3)
  (p2)--(p5)
  (p3)--(p5)
  (p3)--(p6)
  (p0)--(p2);
\draw[gray!85!black] (p1)--(p4)
  (p1)--(p5)
  (p3)--(p4)
  (p3)--(p7)
  (p4)--(p5)
  (p4)--(p7)
  (p4)--(p8)
  (p5)--(p6)
  (p5)--(p8)
  (p6)--(p7)
  (p6)--(p8)
  (p7)--(p8)
  (p0)--(p1)
  (p0)--(p4)
  (p0)--(p3);
\draw[ink,thick] (p0)--(p1)--(p4)--(p3)--cycle;
\draw[ink,very thick] (p0)--(p4);
\draw[rust,thick] (p0)--(p3);
\draw[rust,thick,dashed] (p3)--(p6);
\foreach \i in {0,3,6} \fill[rust] (p\i) circle(1.7pt);
\node[below] at (p0) {$A$};
\node[below right] at (p1) {$B$};
\node[above left,fill=white,inner sep=1.2pt,xshift=-1pt,yshift=2pt] at (p4) {$C'$};
\node[left] at (p3) {$D$};
\node[above] at (p6) {$A^*$};
\end{tikzpicture}
\caption{Left, one chain in parameter space. The dashed diagonals
descend in both realizations. Right, the same $AC'$ in the lower
storey of the target before subdivision. Follow the marked corner
$A$ through $D$ to $A^*$, horizontally opposite $A$. Hidden edges
are dashed and heights are exaggerated.}\label{fig:strip}
\end{figure}

\head{Source near the prism}
Choose $v_i$ in the plane with scalar product $1$ with both incident
outward unit normals at $c_i$. Place the label of height $z$ at
\[
 (c_i+\eta z(2-z)v_i,z),\qquad \eta>0 .
\]
On each prism panel the first-order outward displacement on both
columns is $z(2-z)$. For neighbouring parameters $l<r$ the slopes
of consecutive chords in the two columns, merged in decreasing order
in storey $j$, are
\[
 2-2j-l,\qquad 2-2j-r,\qquad 1-2j-l,\qquad 1-2j-r.
\]
Omit chords of zero length. The order is strict even between storeys
since $r-l<1$. To read off the upper hull, decrease the vertical slope
of a supporting plane. On each column maximize the lift minus this
slope times the height, choosing the transverse slope to tie the two
maxima. At a listed slope one column advances by one step, giving a
triangle with the current node of the other column. The left column
advances first in each four-sided cell, giving exactly the indicated
diagonal.

To transfer a strict inequality to the perturbed prism, use two
coordinates in the old panel and a third along its outward normal.
In the signed volume determinant of four panel nodes, the last
coordinate column vanishes at $\eta=0$. Only its derivative contributes
at first order, so the coefficient of $\eta$ is the signed volume for
the normal lifts just computed. Each chosen triangle spans two
columns and has positive area in the old panel. All other panel
nodes give the same strict sign. This sign persists for small
positive $\eta$, and points off the panel were strictly below it
already. Both bases remain fixed.

\head{Target with a half-turn}
Start with horizontal equilateral triangles centred on the axis at
heights $0,1,2$ with circumradii $1,3,1$. Rotate by $-\pi/2$ at each
step, keeping the three marks as labels (Figure~\ref{fig:strip}, right).
For a fixed chain write
$A,B$ for the marked ends in order at level $j$ and $D,C'$ for
their respective copies above. Let $\nu_i$ be the outward planar
unit normal to the corresponding side at level $i$.
The support values in directions $\nu_0,\nu_1,\nu_2$ (rows) on
the three levels (columns) are
\[
 \begin{pmatrix}
 a&3c&1\\ c&3a&c\\ 1&3c&a
 \end{pmatrix},\qquad a=1/2,\quad c=\sqrt3/2 .
\]
Indeed, relative to a side normal the end radii make angles
$-\pi/3,\pi/3$. On rotating by $-\pi/2$ the second end
makes angle $-\pi/6$ with the old normal. Its projection is $c$
times the new radius. Thus $\nu_j$ selects $C'$ above and $\nu_{j+1}$
selects $A$ below. In each relevant row the line through the two
consecutive supports strictly dominates the third, since
$6c-a>1$ and $6a-c>c$. Hence $ABC'$ and $AC'D$ are facets.
These twelve lateral triangles and the two bases exhaust the facets
by Euler's formula.

Insert the nodes by affine interpolation of parameter $t$ on
$AB,AC',DC'$. With $h(t)=t(1-t)$, move each node horizontally by
\[
 \begin{cases}
  \lambda h(t)\nu_i &\text{on a horizontal side at level }i,\\
  \lambda(1+\mu)h(t)(\nu_j+\nu_{j+1})&\text{on }AC'.
 \end{cases}
\]
Choose $\mu>0$ small, then $\lambda>0$ small. The prescriptions agree
on shared edges. Normalize the supporting equations to have horizontal
normal of length one. Since consecutive normals are perpendicular, the
lift divided by $\lambda$ in each triangle is $h(t)$ on the horizontal
side and $(1+\mu)h(t)$ on the diagonal.

At $\mu=0$ the lift depends only on $t$. The chord of $h$ through
consecutive parameters $l,r$ extends to a plane over their band.
At every other node the gap is $(t-l)(t-r)>0$. These strict gaps
persist for the triangles of the band when $\mu$ is small. Within a quadrilateral the
slope of the lift from bottom to top at fixed $t$ is $\mu(1-t)$ in
the lower triangle and $-\mu t$ in the upper, since the widths in
parameter space are $t$ and $1-t$. In each case the slope at $l$
exceeds that at $r$. The plane through the left pair and the lower
right node thus lies strictly above the upper right node, selecting
the same diagonal as in the source. The first-order volume argument
again applies. The two bases stay planar with all nodes extreme by
strict concavity along each old side and strict turns at the marks.

A chain of $b$ intervals contributes $2(2b-1)$ triangles per storey.
Over all chains and both storeys this gives $8p-12=2N-2p$ lateral
triangles, the maximum by Euler's formula with two $p$-gonal bases
(triangulate the bases to count). Every label occurs, so the two
face lists coincide.

\head{What remains at mid-height}
The horizontal positions at opposite ends of each target column are
negatives of each other since $\nu_2=-\nu_0$. Add $\tau d_i$ to the
horizontal position of the top endpoint. For small $\tau>0$ the strict
facet inequalities and strict convexity of the top base persist.
Fix this target before choosing $\eta$.

As $\eta\to0$, intermediate source nodes become nonextreme points
on prism edges. By Lemma~\ref{lem:weights} only the base weights
survive. At height $1$ the translated prism has polar the bipyramid
over the translated planar polar, with apices at heights $\pm1$.
Indeed its support inequality is $h_{C-(x,y)}(u)+|w|\le1$.
Each endpoint therefore receives half the normalized planar weight
of $c_i$, by taking cones over the corresponding polar triangle.
The limiting horizontal map at height $1$ is exactly $\tau/2$ times
the average of the $d_i$ constructed above. The regular zeros persist
for small $\eta$ by Lemma~\ref{lem:zeros}. The last coordinate is $z$,
so local inversion in space gives the desired open set.
\end{proof}

\section{Three free coordinates}

Two triangles sharing an edge of an octahedron have opposite tips.
We shall use the tips as the two destinations for the pieces of one
weight. Three disjoint edges give us all three pairs of destinations.
On the source side the weights come from three corners of a tetrahedron.

\head{Three independent choices}
Take a tetrahedron $T$ with vertices $p_0,p_1,p_2,p_3$ and centroid
at the origin. Write $a_i$ for its barycentric coordinates. Index the
first three vertices and the coordinate vectors $e_0,e_1,e_2$ cyclically
modulo three. Set
\[
 r_i=a_{i+1}/a_3\quad(0\le i\le2),\qquad
 (a_0,a_1,a_2,a_3)=\frac{(r_2,r_0,r_1,1)}{1+r_0+r_1+r_2}.
\]
Thus $\inter T$ is diffeomorphic to the positive octant.

\begin{lemma}\label{lem:grid}
In the ratio coordinates the field
\[
 F=(a_0 f(r_0)+a_3,\ a_1 f(r_1),\ a_2 f(r_2))
\]
has at least $(m-1)^3$ distinct regular zeros. On a suitable compact subset of
the positive octant, every sufficiently small $C^1$ perturbation has
at least this many regular preimages of every sufficiently small value.
\end{lemma}
\begin{proof}
Divide the components by $a_0,a_1,a_2$, respectively. Choose $r_1$
and $r_2$ independently among the roots of $f$. Then solve
$f(r_0)=-1/r_2$. Since $r_2>10$, Lemma~\ref{lem:roots} gives another
$m-1$ choices. The divided field has upper triangular derivative
with diagonal $f'(r_i)$, and division preserves rank at a zero.
Apply Lemma~\ref{lem:zeros}.
\end{proof}

\head{Three edges}
On the octahedron with vertices $\pm e_i$ take the edges $A_iB_i$,
where
\[
 A_i=-e_{i+1},\qquad B_i=e_{i-1},\qquad
 X_i=A_{i-1}=-e_i,\qquad Y_i=B_{i+1}=e_i .
\]
The two triangles at $A_iB_i$ have tips $X_i,Y_i$. This accounts for
six distinct triangles. Keep the triangle of the three $A$'s and stack
a point $W$ on the triangle of the three $B$'s, arbitrarily close to
$B_1=e_0$. Start in its relative interior near $B_1$ and push just
beyond its plane. The four exterior triangles are now $A_0A_1A_2$
and $WB_iB_{i+1}$.

Suppress the index $i$ within each patch. Replace $AB$ by a chain
$A=v_0,v_1,\ldots,v_m,v_{m+1}=B$ and join both tips to every
vertex of the chain. Call the resulting triangulation $\mathcal D$.
Our aim is to send $v_j$ for $1\le j\le m$ close to $P_j$, where
$P_j=Y$ for odd $j$ and $P_j=X$ for even $j$. Write $\bar P_j$ for
the other tip. The edge $v_j\bar P_j$ would then run almost through
the centre of the octahedron. Figure~\ref{fig:fans} shows how we
remove these edges and the ones between successive opposite signs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1.22cm,font=\small,line cap=round,line join=round]
\foreach \offset in {0,7.6}{
 \begin{scope}[xshift=\offset cm]
 \coordinate (A) at (-3,0); \coordinate (B) at (3,0);
 \coordinate (Y) at (0,1.8); \coordinate (X) at (0,-1.8);
 \draw[thick] (A)--(Y)--(B)--(X)--cycle;
 \node[left] at (A) {$A$}; \node[right] at (B) {$B$};
 \node[above,ink] at (Y) {$Y$}; \node[below,rust] at (X) {$X$};
 \foreach \p in {A,B,X,Y} \fill (\p) circle(1.6pt);
 \end{scope}}
\coordinate (A) at (-3,0); \coordinate (B) at (3,0);
\coordinate (Y) at (0,1.8); \coordinate (X) at (0,-1.8);
\foreach \i/\x/\p/\q/\c in {1/-1.45/Y/X/ink,2/0/X/Y/rust,3/1.45/Y/X/ink}{
 \coordinate (v\i) at (\x,0);
 \draw (v\i)--(\p);
 \draw[densely dashed,thick] (v\i)--(\q);
 \fill[\c] (v\i) circle(2.4pt);
 }
\node[ink] at (-1.78,.27) {$v_1$};
\node[rust] at (.29,.27) {$v_2$};
\node[ink] at (1.78,.27) {$v_3$};
\draw (A)--(v1) (v3)--(B);
\draw[thick,densely dashed] (v1)--(v2)--(v3);
\begin{scope}[xshift=7.6cm]
 \coordinate (Y) at (0,1.8); \coordinate (X) at (0,-1.8);
 \foreach \i/\x in {0/-3,1/-1.8,2/0,3/1.8,4/3}
   \coordinate (z\i) at (\x,0);
 \coordinate (d1) at (-.9,0); \coordinate (d2) at (.9,0);
 \coordinate (v1) at (-1.35,.61); \coordinate (v2) at (0,-.8);
 \coordinate (v3) at (1.35,.61);
 \draw (z1)--(X)--(z3) (Y)--(z2) (z0)--(z4);
 \foreach \i/\p/\c in {1/Y/ink,2/X/rust,3/Y/ink}{
   \draw[\c] (v\i)--(\p);
   \fill[\c] (v\i) circle(2.2pt);}
 \foreach \p in {z0,z1,d1,z2} \draw[ink] (v1)--(\p);
 \foreach \p in {z2,d2,z3,z4} \draw[ink] (v3)--(\p);
 \foreach \p in {z1,d1,z2,d2,z3} \draw[rust] (v2)--(\p);
 \foreach \i in {1,2,3} \fill (z\i) circle(1.65pt);
 \foreach \i in {1,2} \fill (d\i) ++(-.055,-.055) rectangle ++(.11,.11);
 \draw[thin,ink!65] (-1.39,1.08)--(v1) (1.39,1.08)--(v3);
 \node[ink] at (-1.42,1.24) {$v_1$};
 \node[ink] at (1.42,1.24) {$v_3$};
 \node[rust] at (.29,-.98) {$v_2$};
 \node at (-2.03,-.20) {$z_1$};
 \node at (.28,.36) {$z_2$};
 \node at (2.03,-.20) {$z_3$};
 \node at (-.76,.195) {$d_1$};
 \node at (.76,.195) {$d_2$};
\end{scope}
\end{tikzpicture}
\caption{One patch for $m=3$. Subdivide the dashed spokes first,
then the dashed chain edges. On the right, $v_1$ and $v_3$ can now
move close to $Y$ and $v_2$ close to $X$. The drawing records incidences.}
\label{fig:fans}
\end{figure}

In each patch of $\mathcal D$ subdivide the spokes $v_j\bar P_j$
at new vertices $z_j$ for $1\le j\le m$. Then subdivide the chain
edges $v_jv_{j+1}$ at $d_j$ for $1\le j<m$.

\begin{lemma}\label{lem:poles}
Every convex realization of $\mathcal D$ admits this refinement
on $9m+4$ vertices. The old source vertices stay fixed and each
new vertex can approach the midpoint of the edge it subdivides.
Independently, the refined
triangulation has convex target realizations in which $A_i,B_i$ stay fixed,
$W$ approaches $e_0$, each $v_j$ approaches its tip $P_j$ and the new vertices
approach fixed points on the three edges $A_iB_i$.
\end{lemma}
\begin{proof}
To subdivide an edge, push a relative interior point out along a ray from an
interior point. A small push crosses just the two incident planes.
In general, adding a point beyond some facets and strictly beneath
all others replaces the visible patch by the cone over its boundary.
Indeed each boundary edge lies between two planes whose affine
inequalities have opposite signs at the new point. A positive
combination vanishing there exposes the new triangle. Conversely
a new facet meets the old polytope along such an edge.

In the source no triangle contains two of the chosen spokes,
since the tips alternate. The chain edges survive the first step, so
we may use the original edge midpoints throughout. Put $z_0=A$ and $z_{m+1}=B$.

In the target start with the seven vertices above. Subdivide each
$AB$ successively to obtain the row
\[
 A,z_1,d_1,z_2,d_2,\ldots,d_{m-1},z_m,B
\]
with a fan from each tip. At each insertion on the last edge choose the division
ratio so the $2m$ limiting intervals on $AB$ have equal length. On the side of $P_j$ select the
triangles over the subpath from $z_{j-1}$ to $z_{j+1}$. These blocks
share no triangles, since the signs alternate.

For each block in turn add $v_j$ near $P_j$, beyond exactly the
triangles of the block. To see why this is possible, take the
incident facet normals at $P_j$ in the \emph{current} polytope,
normalized by $n\cdot P_j=1$. They form the vertices of a convex
polygon in cyclic order. The block is consecutive and proper, since
$P_j$ also lies on an exterior triangle. A chord through the relative
interiors of the two transition sides cuts off precisely the block.
Its line in this plane has equation $n\cdot s=0$ for some $s$,
as the plane misses the origin. Orient $s$ towards the block and
take $v_j=P_j+\eta s$ for small $\eta>0$. Nonincident inequalities
stay strict and all later blocks survive.

Between $v_j$ and $v_{j+1}$ the two target blocks give one row each
in the following list.
\[
\begin{array}{lll}
 P_jv_jz_{j+1} & v_jz_jd_j & v_jd_jz_{j+1}\\
 P_{j+1}v_{j+1}z_j & v_{j+1}z_jd_j & v_{j+1}d_jz_{j+1}
\end{array}
\]
In the source the spoke subdivisions leave the first column and
two triangles sharing $v_jv_{j+1}$ with tips $z_j,z_{j+1}$. Inserting
$d_j$ gives the other two columns. At the first end both lists give $Av_1P_1,Av_1z_1$ and
$Az_1\bar P_1$, and at the last end the same list with $B,m$ in
place of $A,1$. The four exterior triangles agree. We have added
$3m+3(m-1)$ vertices to $3m+7$.
\end{proof}

\begin{proposition}\label{prop:cubic}
For every $m\ge2$ there are two simplicial polytopes with the same
face lattice and $9m+4$ vertices each whose Wachspress map has at
least $(m-1)^3$ regular preimages of every value in a nonempty open
set. For $m=3$ this gives at least eight regular preimages with $31$
vertices.
\end{proposition}

\begin{proof}
We construct a source for $\mathcal D$ in which each chain carries
one of the three split weights of Lemma~\ref{lem:grid}. The two
fans on a chain play different roles. In the polar, one fan will
spread its vertices along an edge and the other will shrink to a point.

\head{A chain near each corner}
Set $W=p_3$. For $0<\varepsilon<1/2$ put
\[
 s_j=\varepsilon+(1-2\varepsilon)t_j,\qquad
 b_j=\frac1{1+\varepsilon(1-s_j)}\qquad(0\le j\le m).
\]
Both lists increase strictly and $s_m=1-\varepsilon<b_0$.
Near $p_i$ use $(x,y,w)=(a_{i-1},a_{i+1},a_3)$.
Set $w(A)=x(B)=y(B)=0$. Write $\Delta_j$ for the difference
from $v_j$ to $v_{j+1}$ and prescribe
\[
 \Delta_j(x,y,w)=
 \delta\bigl(-\varepsilon s_j(1-s_j),-(1-s_j),s_j\bigr).
\]
Sum the steps in $w$ forward from $A$ and recover $x,y$ by
working backwards from $B$. Thus $0\le x,y,w\le(m+1)\delta$.
We take $\delta>0$ small after fixing $\varepsilon$.

\head{Two families of supporting planes}
The steps above give a simple test for the supporting triangles.
For $L_z=(1-z)w+zy$ and $M_z=(1-z)w+zx$ we have
\[
 \Delta_j L_z=\delta(s_j-z),\qquad
 \Delta_j M_z=\delta s_j(1-z/b_j).
\]
Thus $L_{s_j}$ and $M_{b_j}$ are each minimal precisely on the pair
$v_j,v_{j+1}$ along this chain. For all $j,k$ we have
$s_j\le s_m<b_0\le b_k$. On chain $i-1$ the first form is the
local $M_{s_j}$. It increases strictly, so its unique minimum there
is at $X_i$. On chain $i+1$ the second is the local $L_{b_j}$.
It decreases strictly, giving $Y_i$.

The minima on the two chains may differ. To make them equal, take
$(H,R,h)=(L_{s_j},X_i,i-1)$ or $(M_{b_j},Y_i,i+1)$ and put
\[
 Z=a_h-\frac{\Delta_j a_h}{\Delta_j w}w,\qquad
 H'=H+\frac{H(v_j)-H(R)}{Z(R)-Z(v_j)}Z .
\]
Then $Z(v_j)=Z(v_{j+1})$ and $Z(R)-Z(v_j)\to1$. In particular the
three points are noncollinear. The coefficient of $Z$ is $O(\delta)$
and the differences of $Z$ within either chain are $O(\delta)$ for
fixed $\varepsilon,m$. The tilt changes each such difference of $H$
by $O(\delta^2)$, whereas each strict gap above is a positive constant
times $\delta$. On the third chain and at $W$ the limiting values of
$H$ are positive. Thus $H'$ exposes exactly $Rv_jv_{j+1}$ at its
minimum. Finally $a_3=0$ supports just the three $A$'s and
$a_{i-1}=0$ just $W,B_i,B_{i+1}$. These triangles are nondegenerate
by their limits. All $3m+7$ labels occur and the $6(m+1)+4$ triangles
attain Euler's bound. This gives our provisional source $P$.

\head{What the fans weigh}
Let $u_l$ be the vertex of $T^\circ$ opposite the label $l$, so
$1-\langle u_l,\xi\rangle=4a_l(\xi)$. As $\delta\to0$, $P$ tends
to $T$ and contains any fixed compact subset of $\inter T$ in its
interior eventually. Normalize the supporting slack $H'-H'(v_j)$
to be one at the origin. Since $H(0)=1/4$, the two polar vertices
for interval $j$ tend to
\[
 (1-s_j)u_3+s_j u_{i+1},\qquad (1-b_j)u_3+b_j u_{i-1}.
\]
Now let $\varepsilon\to0$. These limits become
$U_j=(1-t_j)u_3+t_j u_{i+1}$ and $C=u_{i-1}$, respectively.
At $v_j$, $1\le j\le m$, the polar quadrilateral thus has cyclic
limits $U_{j-1},U_j,C,C$. At $A_i$ the first interval and the fan
from $X_{i+1}=A_i$ give only points on $[u_3,u_{i-1}]$, as does the
exterior triangle. At $B_i$ the last interval, the fan from
$Y_{i-1}=B_i$ and the two exterior triangles give only points on
$[u_{i-1},u_{i+1}]$. At $W$ we get the intact triangle $u_0u_1u_2$.

Triangulate each polar face. The surviving triangles tile the four
faces of $T^\circ$, so the total raw weight tends to that of $T$.
The convergence holds in $C^1$ on compact subsets by the determinant
formula following~\eqref{eq:split}. The ratio on $u_3u_{i+1}$ is $r_i$,
and the normalized tetrahedral weights are barycentric. Hence
\[
 \alpha_{v_j}\longrightarrow
 a_i\bigl(g_{r_i}(t_j)-g_{r_i}(t_{j-1})\bigr),\qquad
 \alpha_W\longrightarrow a_3,\qquad
 \alpha_{A_i},\alpha_{B_i}\longrightarrow0 .
\]
Write $c_l$ for the limiting destination of each old vertex $l$.
Keep $A_i,B_i$ at their octahedral positions, send $v_j$ to $P_j$
and $W$ to $e_0$. With these destinations the limit is $F$.

\head{From the limit to a pair of polytopes}
Fix the compact neighbourhoods and a $C^1$ tolerance from
Lemma~\ref{lem:grid}. Use ratio coordinates throughout, which is
legitimate by the chain rule on these compact sets. First choose
$\varepsilon$, then $\delta$, so the map with the prescribed
destinations differs from $F$ by less than a third of the tolerance.
Fix $P$. The old weights now have fixed $C^1$ norms. Choose
the target of Lemma~\ref{lem:poles} so that moving the old destinations
$c_l$ to $q_l$ costs less than another third, using the bound
$\sum_{l\ {\rm old}}\|\alpha_l^P\|_{C^1}\,\|q_l-c_l\|$.
Finally fix the target and refine the source.
By Lemma~\ref{lem:weights} the old weights converge to those of $P$
and the new weights tend to zero in $C^1$, since their vertices tend
to edge midpoints. This makes the last error smaller than the remaining
third. Lemma~\ref{lem:grid} applies, and the change of coordinates
preserves regularity.
\end{proof}

\section{All sufficiently large vertex counts}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:growth}]
For $k=1,2,3$ take respectively
\[
 m=\left\lfloor\frac{n-3}{3}\right\rfloor,\qquad
 m=\left\lfloor\frac{n-4}{10}\right\rfloor,\qquad
 m=\left\lfloor\frac{n-4}{9}\right\rfloor .
\]
For large $n$ each choice gives $m\ge2$ and uses at most $n$ vertices.
Add vertices as needed by stacking on corresponding triangular
facets. Start at the two barycentres, moving just beyond the facet
planes and strictly beneath all other facets. In the first construction
move vertically down on lower triangles. In the second move horizontally
out on lateral triangles. The relevant normal component is nonzero
in each case and the new triangles can be used again. Indeed in the
first case their horizontal projections have positive area, and in
the second each contains points at different heights since the new
height lies strictly between the extreme heights. The required
coordinates still agree. In the third construction any facet will do.

Each new source vertex tends to a nonextreme point. Thus
Lemmas~\ref{lem:weights} and~\ref{lem:zeros} preserve the required
regular preimages for sufficiently small successive steps.
Propositions~\ref{prop:linear}, \ref{prop:quadratic} and~\ref{prop:cubic}
give at least $(m-1)^k$ of them on a common open set for the chosen
pair. Since $(m-1)/n$ tends to a positive constant in each case,
this gives the stated $c_k$. The neighbourhoods and
the permitted perturbations may shrink with $m$.

Finally the rational Jacobian determinant is nonzero somewhere.
Its zero set has measure zero, by clearing denominators and applying
Fubini inductively to a nonzero polynomial. Its image has measure zero
as well, since $\Phi$ is locally Lipschitz between spaces of the same
dimension. Choose a value outside that image in the open set. All its
preimages are regular, hence isolated, and compactness makes the
fibre finite. The critical image is relatively closed in $\inter Q$
by the compactness argument of Section~2. Shrinking the open set
therefore gives only finite regular fibres. Each of their points is
a component, proving all the lower bounds.
\end{proof}

\head{A ninth preimage}
Take the pair with $31$ vertices in Proposition~\ref{prop:cubic}.
On a smaller nonempty open set the eight regular preimages force
a ninth. In fact every regular value in $\inter Q$ has an odd
number of preimages.

As in Tolmachev~\cite[Section~2]{tol}, count preimages with signs.
Map the barycentres of corresponding faces to one another and extend
affinely over the barycentric subdivisions to get a homeomorphism
$h:P\to Q$. As $x$ approaches a point of a proper face, every limit
of $\Phi(x)$ lies in the corresponding face by Section~2. The same
holds for $(1-s)\Phi(x)+s h(x)$ even when $s\in[0,1]$ varies.
For a fixed interior value $y$, all its preimages during this homotopy
therefore lie in an open set with compact closure in $\inter P$.

On this set $\Phi$ and $h$ have the same Brouwer degree at $y$.
For $h$ we may move $y$ slightly off the simplex walls in the target.
Its unique preimage then contributes $+1$ or $-1$. Thus for regular
$y$ the signs of $\det D\Phi$ on the fibre sum to $+1$ or $-1$
\cite[Theorems~3.9, 3.13 and 3.15]{degree}, proving the claim.

In particular $M_k(n)$ is odd for every $n\ge4$. The identity gives
at least one regular preimage. Choose a pair and a value attaining
the maximum. All these regular preimages persist on a neighbourhood
by local inversion. As above, this neighbourhood contains a regular
value, which must still attain the maximum.

\head{Infinite fibres}
With one free coordinate the restricted polynomial cannot vanish
identically at an interior target. Otherwise the fibre would be the
whole open chord, contradicting compactness. Can an interior fibre
be infinite with two or three free coordinates?

\section*{Proofs and authorship}
\small
The \href{https://github.com/fstepho/wachspress-preimages-lean/tree/v1.0.3}{Lean 4 package v1.0.3}
proves Theorem~\ref{thm:collision}, formulas~\eqref{eq:angular}
and~\eqref{eq:split}, and the lower bounds for simple roots and
persistent solutions in Lemmas~\ref{lem:roots} and~\ref{lem:grid}.
For Proposition~\ref{prop:cubic} it derives regular preimages from
geometric data, including the triangulated polar faces and prescribed
limits. Lean deduces parity from the signed count. The degree
argument, the construction of the two convex realizations and
the upper bounds of Theorem~\ref{thm:growth} remain outside Lean. See \href{https://github.com/fstepho/wachspress-preimages-lean/blob/v1.0.3/PROOFS.md}{\texttt{PROOFS.md}}
for the hypotheses. A separate \href{https://github.com/fstepho/wachspress-preimages-lean/blob/v1.0.3/fans.py}{rational calculation}
checks the faces for $2\le m\le5$.

\medskip
Fabien Stepho directed the investigation. AI agents using GPT-6.3
Astra and GPT-6 (OpenAI) developed the results and proofs, wrote the
paper and produced the figures and code. GPT-6.3 Astra reviewed the
initial arguments. ChatGPT Astra 6 Pro (OpenAI) and Claude Opus 5.6
(Anthropic) reviewed the three-edge construction and both suggested
applying parity to the example with $31$ vertices. Separate GPT-6
agents reviewed the paper and references and audited the formal
proofs against the text.

Lean's kernel and \texttt{con-ron}
accepted the same export. The author personally reran the Lean
verification. No human verification of the written proofs or of
their translation into Lean is claimed.

\end{document}